\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=1.02in,bottom=1.02in,headheight=23pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,booktabs,enumitem,xcolor,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{5pt}
\newtheoremstyle{tidy}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathsf T}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\Pot}{\mathcal S}
\newcommand{\Mo}{\mathcal M^\circ}
\newcommand{\Lt}{\tilde\Lambda}
\newcommand{\xo}{\hat x}
\newcommand{\xf}{\check x}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{23.2}{28}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\hfill{\small\sffamily\color{dim}\releasedate}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}
\newcommand{\shorttitle}{How many films span a folded ring?}
\newcommand{\releasedate}{3 January 2027}
\pdftrailerid{}
\hypersetup{pdftitle={How many films span a folded ring?},pdfauthor={Adam Guetz}}

\begin{document}
\front{How many films span a folded ring?}{Scattering equations, maximal surfaces and the momentum amplituhedron}

\noindent Lay a closed chain of $n$ rigid bars flat in the plane twice, once open and once folded. The two drawings together are a
closed polygon in $\R^{2,2}$ whose sides are null vectors. Such rings are the momenta of $n$ massless particles in four dimensions,
and the interior points of the $m=4$ amplituhedron give such rings. A \emph{film} of the ring is a disk with $n$ marks on its rim that
spans the polygon and is given by polynomials. Its marks are a positive solution of the scattering equations. \textbf{If all planar
sums of the ring are positive, there is exactly one film}, and it has the largest area of all surfaces over the open drawing with this edge and slope
at most one. In general there is one film for each flat sheet of paper that folds onto the ring. It follows that a conjecture of He, Kuo and Zhang about the
momentum amplituhedron holds for all $n$ if the planar sums are positive, in four and in three dimensions. Without this
condition it holds for $n\le7$, but not for $n=14$: a ring made from seven small integer vectors has two films.

\begin{figure}[ht]
\centering
\includegraphics[width=.93\linewidth]{film.pdf}
\caption{The film of a ring of seven bars. Left: the disk with one mark for each bar. Middle and right: its image in the open and in
the folded drawing, with the same circles and rays. Each bar is the image of one mark, and each corner is the image of the whole arc between two
marks.}\label{fig:film}
\end{figure}

\section{Rings, films and sheets}\label{sec:rings}

\lead{Rings}
Let $p,q\ge1$ and $n=p+q+2$. A \emph{ring} consists of vectors $a_1,\ldots,a_n$ and $b_1,\ldots,b_n$ in $\R^2$ with
\begin{equation}\label{eq:closed}
 \sum_{i=1}^n b_ia_i^\T=0
\end{equation}
that turn in the following way. Put $a_{n+1}=(-1)^pa_1$ and $b_{n+1}=(-1)^pb_1$. The angle from $a_i$ to $a_{i+1}$ is
$\theta_i\in(0,\pi)$ to the left, the angle from $b_i$ to $b_{i+1}$ is $\pi-\eta_i$ to the left with $\eta_i\in(0,\pi)$, and
$\sum\theta_i=p\pi$, $\sum\eta_i=q\pi$.

The \emph{corners} are the matrices $M_i=M_{i-1}+b_ia_i^\T$. By \eqref{eq:closed} they close up, $M_n=M_0$, and we read their indices modulo $n$.
For $M=(m_{ij})$ put
\[
 \xo(M)=(m_{11}+m_{22},\,m_{12}-m_{21}),\qquad \xf(M)=(m_{11}-m_{22},\,m_{12}+m_{21}).
\]
Then $4\det M=\abs{\xo}^2-\abs{\xf}^2$. Every side $b_ia_i^\T$ has determinant $0$, so the polygons $\xo_i=\xo(M_i)$ and $\xf_i=\xf(M_i)$ in the
plane have equal sides. They are the \emph{open} and the \emph{folded drawing} of one chain of bars. The open drawing runs clockwise, with the
interior angle $\theta_i+\eta_i$ at the corner $i$.

For corners $i<j$ that are not neighbors, the \emph{planar sum} is
\[
 S(i,j)=\det(M_j-M_i)=\sum_{i<l<m\le j}s_{lm},\qquad s_{lm}=\det(a_l,a_m)\det(b_l,b_m).
\]
The ring is \emph{positive} if all planar sums are positive. In other words, every diagonal is longer in the open drawing than in the folded one.
In physics $a_i$ and $b_i$ are the two spinors $\lambda_i$ and $\tilde\lambda_i$ of a particle, \eqref{eq:closed} is the conservation of momentum, and
the $S(i,j)$ are the planar Mandelstam variables. The usual $k$ is $p+1$.

\lead{Films}
Let $\sigma_1<\cdots<\sigma_n$ be real numbers, $t_i>0$ and $T_i=\prod_{j\ne i}(\sigma_i-\sigma_j)^{-1}$. The marks $\sigma$ and the weights $t$ are a
\emph{positive solution} for the ring if there are pairs $P=(P_1,P_2)$ and $R=(R_1,R_2)$ of real polynomials of degree at most $p$ and at most $q$
with
\begin{equation}\label{eq:solution}
 a_i=t_iP(\sigma_i),\qquad b_i=\frac{T_i}{t_i}\,R(\sigma_i)\qquad(i=1,\ldots,n).
\end{equation}
These are the scattering equations in four dimensions \cite{Wi,RSV,HKZ}. We read polynomials as forms on the projective line, so that $\infty$ is a
point like any other, and do not distinguish solutions that differ by a motion of the line or by a common factor of the $t_i$. The \emph{film} of a
positive solution is the harmonic map
\begin{equation}\label{eq:film}
 M(z)=M_0-\frac1\pi\sum_{i=1}^n b_ia_i^\T\arg(z-\sigma_i),\qquad \im z>0 .
\end{equation}
Between the marks $\sigma_i$ and $\sigma_{i+1}$ it tends to the corner $M_i$, and near $\sigma_i$ it runs along the side from $M_{i-1}$ to $M_i$.
So it is a disk that spans the ring, as in Figure~\ref{fig:film}.

\begin{theorem}\label{thm:one}
A positive ring has exactly one positive solution, and so exactly one film. Its marks maximize
\[
 \Pot(\sigma)=\sum_{i<j}s_{ij}\log(\sigma_j-\sigma_i)
\]
among all $\sigma_1<\cdots<\sigma_n$, and marks and weights depend smoothly on the ring. While $\sigma$ runs once through the projective line,
$P(\sigma)$ makes $p$ half turns to the left and $R(\sigma)$ makes $q$ half turns to the right, both without ever stopping or turning back. The film is
a graph over the inside of the open drawing. It has a larger area than every other graph $\xf=\psi(\xo)$ over it with the same edge and
$\norm{\dd\psi}\le1$.
\end{theorem}

\lead{Sheets}
Write $a$ and $b$ also for the row spaces of the matrices $(a_1|\cdots|a_n)$ and $(b_1|\cdots|b_n)$. Let $C$ be a point of the positive Grassmannian
$\Gr_{>0}(p+1,n)$ with $a\subset C\subset b^\perp$. By Galashin's theorem \cite[Thm.~1.3]{Gal} there is a flat disk $D(C)$ with $n$ straight sides,
whose rim is laid out along the open drawing, together with a pattern of creases such that folding brings the rim to the folded drawing. The
facets are white or black. White ones keep their side up, black ones are turned over. At the corner $i$ the white angles add up to $\theta_i$ and the black
ones to $\eta_i$ \cite[eq.~(5.2)]{Gal}, where the folded drawing is mirrored and the colors change places. (Here we fix one reduced graph for $\Gr_{>0}(p+1,n)$ without vertices of degree two. Its faces are the points where creases meet.)
We call $D(C)$ a \emph{sheet} of the ring. If the open drawing does not cross itself, its inside is the only possible sheet, and for a positive ring it is one. Otherwise a sheet overlaps itself, and
there can be different sheets with the same rim.

\begin{theorem}\label{thm:sheets}
Let $(a,b)$ be any ring, positive or not. Its positive solutions are the local maxima of $\Pot$ on $\sigma_1<\cdots<\sigma_n$, up to motions, and they correspond one to
one to its sheets. In particular, there is a positive solution as soon as there is a $C\in\Gr_{>0}(p+1,n)$ with $a\subset C\subset b^\perp$.
\end{theorem}

\lead{The conjecture}
Let $\Lambda,\Lt\subset\R^n$ have dimension $q+3$ and $p+3$. Suppose that all maximal minors of $\Lt$ have one sign, and also those of $\Lambda$ after a change
of sign in every second coordinate. For $C\in\Gr_{>0}(p+1,n)$ the pair $\Phi(C)=(C\cap\Lambda,\,C^\perp\cap\Lt)$ is a ring
\cite{DFLP}, \cite[Prop.~3.1]{Gal}. Let $\Mo$ be the set of all these rings. Its closure is the momentum amplituhedron of $\Lambda$ and $\Lt$, and we take $\Mo$ as the interior. For a positive solution let $C(\sigma,t)$ be the
row space of the matrix $(t_i\sigma_i^e)$ with $0\le e\le p$. This is a point of $\Gr_{>0}(p+1,n)$, and \eqref{eq:solution} means that $a\subset C(\sigma,t)\subset b^\perp$.
He, Kuo and Zhang conjecture that the map
\begin{equation}\label{eq:map}
 (\sigma,t)\longmapsto\Phi\big(C(\sigma,t)\big),
\end{equation}
which depends on $2n-4$ parameters, is a diffeomorphism onto the interior of the momentum amplituhedron \cite[\S2.2]{HKZ}. They tested this up to
$n=8$, also for rings that are not positive. Their second definition of the region asks for positive planar sums. They note that it agrees with the first one only for special
$\Lambda$ and $\Lt$ \cite[\S2.1]{HKZ}.

\begin{corollary}\label{cor:hkz}\leavevmode
\begin{enumerate}
\item Every positive ring $(a,b)$ with $a\subset\Lambda$ and $b\subset\Lt$ is the image of exactly one $(\sigma,t)$. If all rings in $\Mo$ are positive,
then \eqref{eq:map} is a diffeomorphism onto $\Mo$.
\item In general \eqref{eq:map} is a local diffeomorphism onto $\Mo$. It is one to one if and only if no ring in $\Mo$ has two sheets.
\item It is a diffeomorphism if $p\le2$ or $q\le2$, and so for all $n\le7$.
\end{enumerate}
\end{corollary}

All rings in $\Mo$ are positive, for example, if $\Lambda^\perp$ and $\Lt$ are spanned by the first $p-1$ and the first $p+3$ rows of one $n\times n$ matrix
whose minors of all sizes are positive. This is \cite[Cor.~6.15 and 6.35]{Gal}, which apply by the last paragraph of the proof of Lemma~\ref{lem:escape}. Without a condition of this kind the map need not be one to one.

\begin{proposition}\label{prop:two}
Let $a_1,\ldots,a_7$ be $(16,-10)$, $(13,-1)$, $(4,5)$, $(1,1)$, $(5,4)$, $(1,11)$, $(6,-12)$. Let $a_{15-l}$ be $a_l$ with its two entries exchanged, and let
$b_l=(-1)^{l-1}\bar a_l$, where the bar changes the sign of the second entry. For suitable signs of the $a_l$ this is a ring with $p=q=6$. It has two
different positive solutions. So for $n=14$ there are $\Lambda$ and $\Lt$ for which \eqref{eq:map} is not one to one.
\end{proposition}

So the conjecture is true for every $n$ if both definitions agree. For general $\Lambda$ and $\Lt$ it is true for $n\le7$ and false for $n=14$.

\lead{How the argument goes}
The second derivative of $\Pot$ at a critical point is a product of two quadratic forms, one for $P$ and one for $R$. At a local maximum it takes no positive value. This forces $P$ and $R$ to
turn steadily and in opposite directions, and a count of half turns then shows that all weights are positive. So local maxima are the same as positive solutions, for every ring. A positive
ring has a maximum. There is only one, because its film has the largest area over the open drawing, and the area is a strictly concave function. For general rings the same is true over
each sheet. A sheet always has a film: if marks ran together while the ring moves, two corners of the paper that are not neighbors would lie on one facet, and this is impossible.

\lead{Example: polygons around a conic}
Let $p=2$. Then $C$ is the span of $a$ and one more row $v\in b^\perp$, and it is positive exactly if the lines
$\langle a_i,x\rangle+v_i=0$ bound a convex $n$-gon with its sides in this order. So the $C$ of a given ring are the convex $n$-gons with given
directions of the sides, up to translation and scale, whose $v$ satisfies the two linear equations $\sum v_ib_i=0$. For $C(\sigma,t)$ all sides touch one conic. Theorem~\ref{thm:one}
says that exactly one of the polygons does this. For $n=6$ they form a segment of hexagons, and on it the three long diagonals pass through one point exactly
once (Brianchon).

\lead{What is known}
The potential, its critical points and their number are due to Cachazo, He and Yuan \cite{CHY}. The surface \eqref{eq:film} was written down by McGreevy and
Sever \cite{MS}, see also \cite{Fai}. That $\Pot$ has a maximum if the planar sums are positive was shown by Pipolo de Gioia, Pasterski and Vieira \cite{PPV}. He, Kuo and Zhang
observed in their tests that this maximum has positive weights and lies in the right sector $p$. Lemma~\ref{lem:turns} is the reason. The sheets are Galashin's \cite{Gal}. In
three dimensions Akamine and Fujino \cite{AF} obtained the film, and that it is the only one over its polygon, from a theorem of Jenkins and Serrin \cite{JS}.

That a maximal surface is unique is known for other edges. A smooth edge over a plane curve, with any two of its points farther apart in the plane than in the other factor, bounds exactly one maximal graph. It has the largest area, and
both facts hold in every codimension \cite{Li}. Semi-positive loops at infinity of pseudo-hyperbolic spaces, null polygons among them, bound exactly one complete maximal
surface each \cite{LTW}. In signature $(2,2)$ Evans and Moriani describe all such surfaces with a null polygon at infinity by pairs of polynomials \cite[Theorem~0.1]{EM}. For rings in four dimensions we found neither Theorems~\ref{thm:one} and~\ref{thm:sheets} nor a counterexample as in Proposition~\ref{prop:two}, in the papers that
cite \cite{HKZ} and in work on maximal surfaces.

\section{Critical points}\label{sec:critical}
Let $W(x)=\sum_ib_ia_i^\T\prod_{j\ne i}(x-\sigma_j)$. By \eqref{eq:closed} this $2\times2$ matrix of polynomials has degree at most $n-2$, and
$W(\sigma_i)=b_ia_i^\T/T_i$. Put $E_i=\partial\Pot/\partial\sigma_i=\sum_{j\ne i}s_{ij}/(\sigma_i-\sigma_j)$. Partial fractions give \cite{CHY}
\begin{equation}\label{eq:detW}
 \det W(x)=\prod_j(x-\sigma_j)^2\,\sum_i\frac{E_i}{x-\sigma_i}.
\end{equation}
So $\sigma$ is a critical point exactly if $\det W$ vanishes identically. Then $W=g\,RP^\T$ with a polynomial $g$ and pairs $P$, $R$ of polynomials
without common zeros. The degrees $e,p',q'$ of $g,P,R$ as forms satisfy $e+p'+q'=n-2$. No factor vanishes at a mark, because $W(\sigma_i)\ne0$. So there are
real numbers $t_i,r_i\ne0$ with
\begin{equation}\label{eq:weights}
 a_i=t_iP(\sigma_i),\qquad b_i=r_iR(\sigma_i),\qquad t_ir_i=T_i\,g(\sigma_i).
\end{equation}

\lead{Second derivatives}
Let $B_P(x,y)=\det(P(x),P(y))/(x-y)$, and define $B_R$ in the same way. At a critical point
\begin{equation}\label{eq:hessian}
 \frac{\partial^2\Pot}{\partial\sigma_i\partial\sigma_j}=T_iT_j\,K(\sigma_i,\sigma_j)\quad\text{for all }i,j,\qquad K(x,y)=g(x)g(y)\,B_P(x,y)\,B_R(x,y).
\end{equation}
For $i\ne j$ both sides are $s_{ij}/(\sigma_i-\sigma_j)^2$. For $i=j$ use that the sum over $j$ is $0$ on both sides: on the right because $K$ has degree
$n-4$ in $y$, and $\sum_jT_jf(\sigma_j)=0$ for all polynomials $f$ of degree at most $n-2$. Write $K=\sum c_{\alpha\beta}x^\alpha y^\beta$ with
$0\le\alpha,\beta\le n-4$. For a vector $v$ the second derivative is $\sum c_{\alpha\beta}w_\alpha w_\beta$ with $w_\alpha=\sum_iT_i\sigma_i^\alpha v_i$. Every
$w\in\R^{n-3}$ occurs, and $w=0$ exactly for the three-dimensional space of motions of the line. So $(c_{\alpha\beta})$ is negative semidefinite at every local maximum, and it is negative
definite exactly if the maximum is nondegenerate up to motions.

A pair $P$ without common zeros maps the projective line to itself by the direction of $P(x)$. Let $p'$ be its degree. We call $P$ a \emph{covering} if for every real
direction all $p'$ points with this direction are real and different. Then the direction of $P(x)$ never stops and never turns back on the real line, and it makes $p'$
half turns.

\begin{lemma}\label{lem:definite}\leavevmode
\begin{enumerate}
\item If $g$ is constant and $P$ and $R$ are coverings in opposite directions, then $(c_{\alpha\beta})$ is negative definite.
\item If $(c_{\alpha\beta})$ is negative semidefinite and neither $P$ nor $R$ is constant, then $P$ and $R$ are coverings in opposite directions.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $P$ be a covering to the left. After a rotation of the plane $P_1$ has $p'$ simple zeros $\xi_m$, all of them real and finite, and
$P_2/P_1=\beta-\sum_m\gamma_m/(x-\xi_m)$ with $\gamma_m>0$. Hence
\[
 -B_P(x,y)=\sum_m\gamma_m\,\frac{P_1(x)}{x-\xi_m}\,\frac{P_1(y)}{y-\xi_m},
\]
a sum of squares over a basis of the polynomials of degree at most $p'-1$. For a covering to the right the sign is the opposite one. Products of two such bases
span the polynomials of degree at most $p'+q'-2$, and this is $n-4$ if $g$ is constant.

(ii) Let $C_0$ be the matrix of $K_0=B_PB_R$. Then $(c_{\alpha\beta})=GC_0G^\T$, where $G$ is the matrix of the multiplication by $g$. This multiplication is injective, so $G^\T$ is onto, and $C_0$ is negative semidefinite too. Hence
$K_0(\bar z,z)\le0$ for all $z\in\C\cup\{\infty\}$. If it were $0$ for some $z$, the vector $(1,z,z^2,\ldots)$, or $(0,\ldots,0,1)$ for $z=\infty$, would lie in the kernel of $C_0$, and $K_0(x,z)$ would be $0$ for all $x$. Then $P(x)$ would be parallel to
$P(z)$ for all $x$, or $R(x)$ to $R(z)$. But $P$ and $R$ are not constant. So $K_0(\bar z,z)<0$ everywhere.

We have $B_P(\bar z,z)=-\im(\overline{P_1}P_2)(z)/\im z$. So $P_2/P_1$ is real only on the real line.
At a real point $B_P(x,x)\ne0$ (at $\infty$ use $1/x$), so the direction of $P$ moves there with nonzero speed. So $P$ is a covering. The same holds for $R$. The signs of $B_P$ and $B_R$ are opposite, so the directions are opposite too.
\end{proof}

\section{Maxima are positive solutions}\label{sec:maxima}

\begin{lemma}[Counting half turns]\label{lem:turns}
Every local maximum of $\Pot$ on $\sigma_1<\cdots<\sigma_n$ is nondegenerate up to motions and gives a positive solution. This holds for every ring, positive or not.
\end{lemma}
\begin{proof}
Neither $P$ nor $R$ is constant, because $a_i$ and $a_{i+1}$ are not parallel, and neither are $b_i$ and $b_{i+1}$. So they are coverings in opposite directions, by Lemma~\ref{lem:definite}(ii).
Let $P$ turn to the left. From $\sigma_i$ to $\sigma_{i+1}$, for $i=n$ through $\infty$, it turns by $\theta_i$ and perhaps some more half turns, so $p'\ge p$. In the same interval $R$ turns to the right by $\eta_i$ and
perhaps some more half turns, so $q'\ge q$. But $p'+q'\le n-2=p+q$. So there are no additional half turns, and $g$ is constant. By Lemma~\ref{lem:definite}(i) the maximum is nondegenerate.
Moreover $P$ turns from $\sigma_i$ to $\sigma_{i+1}$ just like $a$ from $a_i$ to $a_{i+1}$. So all $t_i$ have one sign, and \eqref{eq:weights} becomes \eqref{eq:solution} if we
multiply $R$ by $g$.

If $P$ turned to the right and $R$ to the left, we would get $p'\pi\ge\sum(\pi-\theta_i)=(n-p)\pi$ and $q'\pi\ge(n-q)\pi$, and so $p'+q'\ge n+2$. This is too much.
\end{proof}

\begin{lemma}\label{lem:converse}
Every positive solution is a local maximum of $\Pot$, nondegenerate up to motions, and $P$ and $R$ are coverings of degree $p$ to the left and
of degree $q$ to the right.
\end{lemma}
\begin{proof}
Let $\ell$ be a linear form in general position. The $a_i$ make $p$ half turns in steps below one half turn, so the sequence
$\ell(a_1),\ldots,\ell(a_n),(-1)^p\ell(a_1)$ changes its sign exactly $p$ times. Since $t_i>0$, the form $\ell\circ P$ of degree at most $p$ has a zero in each of the $p$
intervals. So all its zeros are real and simple. A common zero of $P_1$ and $P_2$ would lie in an interval with $\ell(a_i)\ell(a_{i+1})<0$ for all general $\ell$, and this
is impossible for $\theta_i<\pi$. So the zeros of $\ell\circ P$ are real and simple for every $\ell$, because a double zero would split into two nonreal ones for some
$\ell$ nearby. This says that $P$ is a covering of degree $p$. To the right it would have to turn by at least $2\pi-\theta_i$ in each interval, which is too much. The same
argument for the vectors $(-1)^ib_i$ with the weights $\abs{T_i}/t_i$ shows that $R$ is a covering of degree $q$ to the right. Finally $W$ and $RP^\T$ agree at the $n$
marks and have degree at most $n-2$. So $W=RP^\T$ and $\det W=0$, and Lemma~\ref{lem:definite}(i) applies.
\end{proof}

Since these maxima are nondegenerate, a positive solution moves smoothly with the ring, by the implicit function theorem. By Lemma~\ref{lem:turns} it remains a positive solution.

\begin{proposition}\label{prop:exist}
Every positive ring has a positive solution whose marks maximize $\Pot$.
\end{proposition}
\begin{proof}
We have $s_{lm}=S(l-1,m)+S(l,m-1)-S(l-1,m-1)-S(l,m)$, where $S=0$ for equal or neighboring corners. So $\Pot=\sum S(i,j)\log u_{ij}$
over all pairs of corners that are not neighbors, with the cross-ratios
\[
 u_{ij}=\frac{(\sigma_j-\sigma_{i+1})(\sigma_{j+1}-\sigma_i)}{(\sigma_j-\sigma_i)(\sigma_{j+1}-\sigma_{i+1})}
 =1-\frac{(\sigma_{i+1}-\sigma_i)(\sigma_{j+1}-\sigma_j)}{(\sigma_j-\sigma_i)(\sigma_{j+1}-\sigma_{i+1})}\ \in(0,1),
\]
where $\sigma_0=\sigma_n$ and all differences are absolute values. If the marks $i+1,\ldots,j$ run together and the others stay away, $u_{ij}$ tends to $0$. So $\Pot\to-\infty$ there, and $\Pot$ has a
maximum \cite{PPV}. By Lemma~\ref{lem:turns} it is a positive solution.
\end{proof}

\section{The film}\label{sec:film}
Let $(\sigma,t)$ be a positive solution of any ring, and let $H$ be the upper half-plane. From $W=RP^\T$ we get
$\partial_zM=\frac{i}{2\pi}R(z)P(z)^\T/\prod_j(z-\sigma_j)$ for the film \eqref{eq:film}. This matrix has rank one, so $M$ is conformal for the square $4\det$, and by
Lemma~\ref{lem:converse}
\[
 \det(\dd M)=-\frac{(\im z)^2\,B_P(\bar z,z)\,B_R(\bar z,z)}{\pi^2\prod_j\abs{z-\sigma_j}^2}\,\abs{\dd z}^2>0 .
\]
So $\abs{\dd\xo}>\abs{\dd\xf}$ in every direction. The film is a conformal harmonic, hence maximal, spacelike surface in $\R^{2,2}$.

\lead{A graph over a flat disk}
The map $\xo\circ M$ from $H$ to the plane is a local diffeomorphism. So $H$ with the flat metric of the plane is a flat disk $D$ with $n$ straight sides, laid out along the open
drawing. On $D$ the other half $\xf$ of the film is a map $\varphi\colon D\to\R^2$ with $\norm{\dd\varphi}<1$. For a matrix $uv^\T$ the direction of $\xo$ is the direction
of $v$ minus that of $u$. So while $x$ runs from $\sigma_i$ to $\sigma_{i+1}$, the direction in which the film leaves the corner $i$ turns by the turn of $P$ plus the turn of $R$: the interior
angle of $D$ is $\theta_i+\eta_i$, and $\theta_i$ comes from $P$ and $\eta_i$ from $R$.

\lead{Positive rings}
For a positive ring the open drawing does not cross itself \cite[Cor.~6.34]{Gal}: for points $M,M'$ on two sides the number $\det(M-M')$ is linear in each point separately, because the sides
have determinant $0$. At the corners it is a planar sum or $0$. So it is positive for two points that do not lie on one side, and then $\xo(M)\ne\xo(M')$. Hence $D$ is the inside of the
open drawing: over a point off the drawing the local diffeomorphism $\xo\circ M$ is proper, so it covers the inside once and the outside not at all.

\section{Why there is only one}\label{sec:unique}
The area of a graph $\xf=\psi(\xo)$ over $D$ with $\norm{\dd\psi}\le1$, measured in $\R^{2,2}$, is $\int_DF(\dd\psi)$ with $F(A)=\sqrt{\det(1-A^\T A)}$.

\begin{lemma}\label{lem:concave}
$F$ is strictly concave on the $2\times2$ matrices with $\norm A<1$.
\end{lemma}
\begin{proof}
Write $A$ as the map $w\mapsto\alpha w+\beta\bar w$ of $\C$ and put $r=\abs\alpha$, $s=\abs\beta$. The singular values are $r+s$ and $\abs{r-s}$, so $F=h(r+s)\,h(r-s)$ with
$h(u)=\sqrt{1-u^2}$. The function $h(u)h(v)$ is strictly concave on the square $\abs u,\abs v<1$: its second derivatives by $u$ and by $v$ are negative, and their determinant is
$(1-u^2v^2)/(h(u)^2h(v)^2)>0$. It decreases strictly in $r$ and in $s$, because its derivatives are $-2r(1-uv)/(h(u)h(v))$ and $-2s(1+uv)/(h(u)h(v))$. Since $\abs\alpha$ and $\abs\beta$ are
convex, the composition is strictly concave.
\end{proof}

\begin{proposition}\label{prop:area}
Let $D$ be the flat disk of a film $\varphi$. Then $\varphi$ has a larger area than every other Lipschitz map $\psi\colon D\to\R^2$ with the same edge and $\norm{\dd\psi}\le1$. Two
positive solutions of one ring with the same disk $D$ are equal.
\end{proposition}
\begin{proof}
Put $V=\psi-\varphi$. It is Lipschitz and vanishes at the rim. By Lemma~\ref{lem:concave}
\[
 h=DF(\dd\varphi)\!:\!\dd V-\big(F(\dd\psi)-F(\dd\varphi)\big)\ge0,
\]
and $h=0$ only where $\dd V=0$. In the conformal coordinate $z$ of the film $DF(\dd\varphi)\!:\!\dd V$ becomes $-\langle\nabla\xf,\nabla V\rangle$. Let $H_\varepsilon$ be $H$ without the
half disks of radius $\varepsilon$ around the marks. Since $\xf$ is harmonic, the integral over $H_\varepsilon$ is an integral of $V$ against the normal derivative of $\xf$ over the
rim. Between the marks $V=0$. On the half circle around $\sigma_i$ the term $l=i$ of \eqref{eq:film} has normal derivative $0$, and the others are smooth, so the integral is $O(\varepsilon)$. The point $\infty$ contributes nothing, because the film is smooth there by \eqref{eq:closed}. For
$\varepsilon\to0$ we get $\int_Dh=\area(\varphi)-\area(\psi)$. So the film has the larger area, and equality holds only for $\psi=\varphi$.

If $\psi$ belongs to a second film over $D$, we can exchange the roles. So the areas are equal and $\psi=\varphi$. The two films are the same surface. Its conformal coordinate is determined up to
motions of $H$, and the marks are the places where the edge runs along the sides. So the marks agree. By $W=RP^\T$ the pair $P$ agrees up to a factor, and so do the weights.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Proposition~\ref{prop:exist} gives a positive solution, and Lemma~\ref{lem:converse} the statement on $P$ and $R$. For a positive ring there is only one disk $D$, the inside of the open drawing. So
Proposition~\ref{prop:area} gives the uniqueness and the largest area. The solution depends smoothly on the ring, because the maximum is nondegenerate.
\end{proof}

\section{When a planar sum vanishes}\label{sec:cut}
Amplitudes split where a planar sum goes to zero. The film shows how (Figure~\ref{fig:break}).

If the marks of a sequence of configurations do not stay apart up to motions, we can pass to a
subsequence and choose the motions such that the marks of a \emph{row} $i+1,\ldots,j$ tend to $0$, while the other marks keep a distance from $0$. Both groups have at least
two marks, so the corners $i$ and $j$ are not neighbors.

\begin{lemma}\label{lem:row}
Let rings converge to a ring, and let critical points of their potentials behave in this way. Then $S(i,j)=0$ for the limit. If instead positive solutions of the rings
have marks that stay apart, they converge to a positive solution, for a subsequence.
\end{lemma}
\begin{proof}
For critical points
\[
 0=\sum_{l\text{ in the row}}\sigma_lE_l=S(i,j)+\sum_{l\text{ in},\ m\text{ out}}\frac{s_{lm}\,\sigma_l}{\sigma_l-\sigma_m},
\]
and the last sum tends to $0$. If the marks stay apart, $W$ converges, and $W(\sigma_i)=b_ia_i^\T/T_i$ is not $0$ in the limit. So $P$, $R$ and the weights, suitably scaled,
converge as well, and the limits of the $t_i$ are not $0$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=.93\linewidth]{break.pdf}
\caption{A ring of six bars. One diagonal is longer in the open than in the folded drawing, and the difference goes to zero from left to right. The marks run together in two groups, and
the middle of the disk is pressed onto the diagonal. In the limit there are two films.}\label{fig:break}
\end{figure}

\begin{proposition}\label{prop:cut}
Let positive rings converge to a ring with $S(i,j)=0$ for one pair of corners, and let all its other planar sums be positive. In the limit the open drawing does not cross itself, and
the diagonal from $\xo_i$ to $\xo_j$ meets it only at its ends.
\begin{enumerate}
\item If this diagonal lies inside, the marks of the sides $i+1,\ldots,j$ run together, and in the limit the film breaks into the films of the two rings that the diagonal cuts off.
Both are positive.
\item If it lies outside, all marks stay apart, and the limit has a film as well.
\end{enumerate}
\end{proposition}
\begin{proof}
The planar sum of two neighboring sides is never $0$ in a ring. So both groups of sides, $i+1,\ldots,j$ and the others, have at least three members. We have $M_i\ne M_j$, since $S(i,j+1)\ne0=S(j,j+1)$.

Let $M$ be a point of the polygon with $\xo(M)$ on the diagonal. We have $\det(M-M_i)\ge0$ and $\det(M-M_j)\ge0$, because both numbers are linear on each side. So $\xo(M)$ is at least as far from $\xo_i$ and $\xo_j$ as
$\xf(M)$ is from $\xf_i$ and $\xf_j$. But $\abs{\xo_i-\xo_j}=\abs{\xf_i-\xf_j}$, so by the triangle inequality for $\xf_i,\xf(M),\xf_j$ both determinants are $0$. If $M$ is a corner, its planar sums with $i$ and with $j$ vanish. If $M$ lies
inside a side, this holds for both ends of the side. This leaves only $M_i$ and $M_j$. In the same way the open drawing does not cross itself.

(i) If the marks stayed apart, the limit would have a film by Lemma~\ref{lem:row}, with $\norm{\dd\varphi}<1$ over the inside of the drawing. Then the ends of the diagonal would be closer in the folded drawing, but $S(i,j)=0$. So a row
runs together, and by Lemma~\ref{lem:row} it is $i+1,\ldots,j$. Write $M_j-M_i=uv^\T$. Let $v$ lie to the left of $a_j$ by the angle $\alpha\in(0,\pi)$. From $S(i,j-1)>0$ it follows that $u$ lies to the right of
$b_j$ by some $\beta\in(0,\pi)$, and from $S(i,j+1)>0$ that $\alpha<\theta_j$ holds exactly if $\beta<\eta_j$. The diagonal leaves the corner $j$ inside the drawing, so $\alpha+\beta<\theta_j+\eta_j$. Hence
$\alpha<\theta_j$ and $\beta<\eta_j$. So $v$ lies between $a_j$ and $a_{j+1}$, and $u$ divides the angle of $b$ in the same way. The same holds at the corner $i$. So each of the two groups of sides, closed by
$\pm uv^\T$, is a ring, with $p_1+p_2=p$ and $q_1+q_2=q$. Its planar sums are planar sums of the limit, so it is positive. The angles of the first polygon, which has $r+1$ sides with $r=j-i$, give
$p_1+q_1=r-1$.

Now choose the motions such that the $r$ marks of the first group stay apart and the others go to $\infty$. No smaller row runs together, because no other planar sum vanishes. Divide $W$ by the product of the
negatives of the other marks. The limit is $W_1(x)=\sum_lb_la_l^\T\prod_{m\ne l}(x-\sigma_m)$, where $l$ and $m$ run through the first group. Its coefficient of $x^{r-1}$ is $uv^\T$. Scale $P$ to norm $1$. Then $P$ and $R$ converge, for a
subsequence, to pairs $P_1$ and $R_1$ with $W_1=R_1P_1^\T$. So their degrees add up to $r-1$, and their directions at $\infty$ are those of $v$ and $u$. The weights have positive limits, because $W_1$ is not $0$ at the marks. The direction
of $P_1$ still turns only to the left. It passes through the directions of $a_{i+1},\ldots,a_j,v$ and returns to that of $a_{i+1}$, so it makes at least $p_1$ half turns. In the same way $R_1$ makes at least $q_1$ to the right. Since
$p_1+q_1=r-1$, these are the exact numbers and the degrees. So we have the positive solution of the first ring, with the mark of the new side at $\infty$. The second ring is treated in the same way.

(ii) Suppose that the marks of the row run together. On half circles around the row that are large compared with the row and small compared with the distance of the other marks, $\arg(z-\sigma_l)$ tends to $\arg z$ for
the marks in the row, and to $0$ or $\pi$ for the others, uniformly and with the first derivative by $\arg z$. So by \eqref{eq:film} the film runs, up to a small error, with constant speed along the straight line from $M_j$ to $M_i$. In the
limit the diagonal lies in the closed inside of the drawing. This is excluded. So the marks stay apart, and Lemma~\ref{lem:row} applies.
\end{proof}

\section{One film for each sheet}\label{sec:sheets}
Now the open drawing may cross itself, and planar sums may be negative.

\lead{Sheets that move}
We compare flat disks by isometries that keep the numbers of the corners. A flat disk with $n$ straight sides and corners only on its rim can be cut into triangles by diagonals. The drawing of the rim and the triangulation of the
$n$-gon determine it. The same triangulation serves for all nearby drawings, and it identifies the disks triangle by triangle, with a distortion that tends to $1$. So it makes sense to say that a disk stays \emph{the same} while the ring
moves. If two families of disks over one path of rings agree at one place, they agree everywhere: the set of these places is open, and it is closed, because isometries that keep the corners converge for a subsequence. The disk of a film moves in this
way, since its diagonals can be continued.

\lead{The film and the paper have the same disk}
Let $(\sigma,t)$ be a positive solution. \emph{The flat disk of its film is $D(C(\sigma,t))$.} Choose $\Lambda\supset a$ and $\Lt\supset b$ as in Section~\ref{sec:rings}, which is possible by
\cite[Prop.~3.2]{Gal}. The set of all $(\Lambda,\Lt,\sigma,t)$ is connected, and both disks move in the sense above. For $D(C)$ this holds because, for our fixed graph, the
whole pattern of creases depends continuously on $C$ and the ring. For the pairs $\Lambda,\Lt$ in the remark after Corollary~\ref{cor:hkz} the ring is
positive, and there both are the inside of the open drawing.

\begin{lemma}[No mark escapes]\label{lem:escape}
Let rings with positive solutions converge to a ring with a point $C\in\Gr_{>0}(p+1,n)$, $a\subset C\subset b^\perp$, and let their disks converge to $D(C)$. Then for a subsequence the
solutions converge to a positive solution of the limit, and its disk is $D(C)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:row} we only have to show that the marks stay apart. Suppose that the row $i+1,\ldots,j$ runs together. Then $S(i,j)=0$ in the limit. As in the proof of Proposition~\ref{prop:cut}(ii), where this follows from \eqref{eq:film} alone, the disks contain
curves from the corner $i$ to the corner $j$ whose drawings tend to the straight line from $\xo_i$ to $\xo_j$, and whose lengths tend to $\abs{\xo_i-\xo_j}$. If we identify the disks with $D(C)$ triangle by triangle, a subsequence converges to a path in $D(C)$ of
at most this length. So it is straight. It is not a single point, because the two corners are different points of the disk. Now fold the paper $D(C)$. The path keeps its length, and its ends
keep their distance because $S(i,j)=0$. So the path is still straight after folding. This has three consequences.

\emph{It crosses no crease}, since a crease would bend it. \emph{It meets no inner point where creases end.} There the white and the black angles add up to $\pi$ each, and the colors alternate. If the path is
straight before and after folding, the angles on one side of it are all white and those on the other side all black. So there would be only one facet on each side, but at least four facets meet at such a point.
So between two consecutive corners of $D(C)$ on the path, the path lies in one closed facet. \emph{Some two consecutive corners on it are not neighbors.} Otherwise the
path would follow at least two sides one after another. It is straight in both drawings, and so in $\R^{2,2}$, but the null vectors $b_la_l^\T$ and $b_{l+1}a_{l+1}^\T$ are not parallel.

So two corners $c,c'$ of $D(C)$ that are not neighbors lie on one facet. By \cite[Lemma~6.24]{Gal} this is impossible for a point of $\Gr_{>0}(p+1,n)$: its permutation is $l\mapsto l+p+1$, and the number
$\rho_{c,c'}$ of that lemma is the least of $p+1$, $q+1$ and the numbers of sides on both ways from $c$ to $c'$. All of them are at least $2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sheets}]
The first statement is Lemmas~\ref{lem:turns} and~\ref{lem:converse}. For the second one let $\mathcal X$ be the set of all $(\Lambda,\Lt,a,b,D)$ with $(a,b)=\Phi(C)$ and $D=D(C)$ for some $C\in\Gr_{>0}(p+1,n)$. Two of its points are close to each other if the
first four entries are close and the disks are the same in the sense above. The set is connected, because the pairs $(\Lambda,\Lt)$ and the $C$ are. A positive solution
with $a\subset\Lambda$, $b\subset\Lt$ gives the point of $\mathcal X$ with $C=C(\sigma,t)$. This map from the set of all $(\Lambda,\Lt,\sigma,t)$ to $\mathcal X$ is a local homeomorphism, because a positive
solution moves smoothly with the ring and remains one. By Lemma~\ref{lem:escape} its image is closed. So every point of $\mathcal X$ is reached, and by Proposition~\ref{prop:area} only once. Every ring with a point $C$ as
in the theorem occurs in $\mathcal X$, by \cite[Prop.~3.2]{Gal}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:hkz}]
First, the pairs of planes $a\subset\Lambda$, $b\subset\Lt$ with $a\perp b$ form a manifold of dimension $2n-4$ near $\Mo$. For this we need that no vector $w\ne0$ of $b$ is orthogonal to $\Lambda$; then the four
equations are independent. Now $w\in C^\perp$ changes its sign at least $p+1$ times, and a vector of $\Lambda^\perp$, which is totally positive of dimension $p-1$, at most $p-2$ times \cite{Karp}.

(i) By Theorem~\ref{thm:one} a positive ring has exactly one positive solution, and then $\Phi(C(\sigma,t))=(a,b)$, since both intersections have dimension $2$. The inverse map is smooth.
(ii) By Theorem~\ref{thm:sheets} the map $(\sigma,t)\mapsto(\Phi(C(\sigma,t)),D(C(\sigma,t)))$ is one to one, and it reaches every pair of a ring in $\Mo$ and one of its sheets. Since solutions move smoothly with the ring, it has smooth local
inverses.
(iii) For a given ring let $\mathcal F$ be the set of all $C\in\Gr_{>0}(p+1,n)$ with $a\subset C\subset b^\perp$. On a connected part of $\mathcal F$ the sheet stays the same. If $p=1$, then $\mathcal F=\{a\}$. If $p=2$, then
$C=a\oplus\R v$, the maximal minors are linear in $v$, and $\mathcal F$ is the image of a convex set. For $q\le2$ use $C^\perp$. If $n\le7$, then $p+q\le5$.
\end{proof}

\section{A ring with two films}\label{sec:two}
Figure~\ref{fig:two} shows the ring of Proposition~\ref{prop:two}. Its folded drawing lies on a line. In complex numbers the sides of the open drawing are $(-1)^{l-1}a_l^2$. Its corners are $(0,0)$,
$(156,-320)$, $(-12,-294)$, $(-21,-254)$, $(-21,-256)$, $(-12,-216)$, $(108,-238)$, $(0,-382)$ and the mirror images of the six in the middle. The drawing has an upper and a lower part, connected by a bridge that
passes through the small hexagon. The bridge can lean to either side, so there are two sheets.

\begin{figure}[ht]
\centering
\includegraphics[width=.97\linewidth]{two.pdf}
\caption{The open drawing of a ring of 14 bars, and its two films. The colors show the two halves of the disk, separated by the thick line. The bridge between the upper and the lower part leans to one side in the first
film, and to the other side in the second one.}\label{fig:two}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:two}]
We have $\sum b_la_l^\T=0$ because $\sum_{l\le7}(-1)^l(u_l^2-v_l^2)=0$ for $a_l=(u_l,v_l)$. The signs of the $a_l$ are chosen one after another such that every step turns to the left by less than a half turn, and one counts
$p=q=6$. The ring has $77$ planar sums, and $12$ of them are negative. Since $s_{15-i,15-j}=s_{ij}$, the potential does not change if the order of the marks is reversed.

The program \texttt{two\_films.py} finds with interval arithmetic that $\Pot$ has a critical point near
\[
 \begin{aligned}
 \sigma=(&0,\ 0.20669,\ 0.33031,\ 0.67088,\ 0.78696,\ 0.80608,\ 0.80635,\\
 &0.80638,\ 0.80639,\ 0.80640,\ 0.80646,\ 0.80864,\ 1,\ \infty),
 \end{aligned}
\]
and that its second derivative is negative definite up to motions. By Lemma~\ref{lem:turns} it is a positive solution. It is not symmetric, so its mirror image is a second one. By \cite[Prop.~3.2]{Gal} there are $\Lambda\supset a$ and
$\Lt\supset b$ as in Section~\ref{sec:rings}. The program also contains an integer matrix whose rows span such an $\Lt$, checks that its $2002$ maximal minors have one sign, and that a change of sign in every second column gives a $\Lambda\supset a$. Then $\Phi(C(\sigma,t))=(a,b)$ for both solutions.
\end{proof}

The number $14$ may not be the least possible one. The closed drawing with the ten corners $(0,4)$, $(-4,-2)$, $(1,2)$, $(1,1)$, $(-4,5)$, $(0,-5)$, $(4,5)$, $(-1,1)$, $(-1,2)$, $(4,-2)$ already bounds two flat disks. But a film needs that every
diagonal of its disk gets shorter by folding. In a numerical search we found no ring with $n\le13$ for which two disks have this property.

\section{Remarks}\label{sec:remarks}

\lead{Paper and film}
For every position of the marks the map \eqref{eq:film} spans the ring, and its energy is $-\frac2\pi\Pot(\sigma)$ in the square $\abs{\dd\xo}^2-\abs{\dd\xf}^2$. For the film the energy is the area, so the area is
$-\frac2\pi\max\Pot$ for a positive ring \cite{PPV}. \emph{A folded paper has area $0$ in this geometry}, because folding keeps all lengths on each facet. So among all ways to map a sheet without stretching it, the folded papers are at one end
and the film is at the other. For the most symmetric rings, whose folded drawing is the star with $n$ corners and $p+1$ turns, the marks are the $n$-th roots of unity. With many bars the film tends, up to motions and scale, to the graph of
$w\mapsto\bar w^{\,p+1}/(p+1)$ over a disk. For a ring with four sides one sequence of sheets with more and more creases is known to approach the film. It comes from the Aztec diamond \cite{CR,BNR}. Does a typical fine
folding of every ring approach its film?

\lead{Three dimensions}
Let $n$ be even and $b_i=(-1)^i\bar a_i$. Then $p=q$, the folded drawing lies on a line, and the ring lies in $\R^{2,1}$. If $(\sigma,t)$ is a positive solution, then so is $(\sigma,\abs{T_i}/t_i)$, with $\bar R$ and $\bar P$ in the places of $P$ and $R$. The marks
determine the weights up to a factor, so $t_i^2=\abs{T_i}$ after scaling. These are the scattering equations of three-dimensional ABJM theory. He, Kuo and Zhang make the same conjecture for them, for matrices $\Lt$ that lead to
positive planar sums \cite[\S3.2]{HKZ}. They note that not every totally positive $\Lt$ does \cite[\S3.1]{HKZ}. For positive planar sums Theorem~\ref{thm:one} confirms the conjecture for every even $n$. The ring of Proposition~\ref{prop:two} shows
that the condition is needed.

\lead{The amplituhedron}
Let $z_1,\ldots,z_n\in\R^4$ be the vectors of an interior point of the $m=4$ amplituhedron of degree $p-1$. Split $\R^4$ into two planes and write $z_i=(\lambda_i,\mu_i)$. If the splitting is chosen such that $\lambda$ makes $p$ half turns to the left in steps below a half turn, the matrices $M_i$ with
$M_i\lambda_i=\mu_i$ and $M_i\lambda_{i+1}=\mu_{i+1}$ are the corners of a positive ring, and its planar sums are the brackets $\det(z_i,z_{i+1},z_j,z_{j+1})$ divided by positive numbers \cite[Thm.~8.3 and eq.~(8.10)]{Gal}. So every such point has exactly one film. It depends on
the plane that is divided out, the line at infinity. The canonical form of the amplituhedron is a sum over many solutions of the scattering equations. For $p=2$ the film carries at least $1/18$ of it \cite{Share}, and \cite{Pole} shows which solutions
carry a pole. Lam asks for a version of the scattering equations and of the conjecture that does not need this choice \cite[Remark~4.20]{Lam}.

\lead{Positive sums alone are not enough}
The planar sums of a ring in four dimensions satisfy relations, and Theorem~\ref{thm:one} uses them. For example, let $n=6$ and take $10,8,8,2,2,1,1,1,1$ for $S(0,2),S(1,4),S(3,5),S(0,4),S(1,5),S(0,3),S(1,3),S(2,4),S(2,5)$. Their potential has two local
maxima with $\sigma_1<\cdots<\sigma_6$, so by Lemma~\ref{lem:turns} and Theorem~\ref{thm:one} these numbers come from no ring. For the associahedron the uniqueness is known if in addition $s_{ij}<0$ for all $i,j<n$ that are not neighbors \cite{AHL}.

\lead{Checks}
The programs that come with this paper check \eqref{eq:hessian} exactly for 280 random positive solutions, Lemma~\ref{lem:definite} exactly at 408 random critical points, Theorem~\ref{thm:one} for 120 random positive rings with up to nine bars and eight starts for each, the example of
Section~\ref{sec:rings} for 40 rings with six bars, and the last remark. The proofs do not use them, except that Proposition~\ref{prop:two} rests on the interval arithmetic of \texttt{two\_films.py}. The figures are computed from the films.

\clearpage
\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.

Version 2 corrects three sentences: the abstract names the condition on the slope, as Theorem~\ref{thm:one} does; a ring that is not positive may have no sheet; and the limit of the film for many bars contains the conjugate of $w$. The reference \cite{EM} is new. The results and the proofs are those of version 1.\par}

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2027 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.\end{minipage}
\end{document}